\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,needspace}
\usepackage{hyperref}
\definecolor{ink}{HTML}{17364B}
\definecolor{accent}{HTML}{096669}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Two exponential maps determine the scale of Abel differences},pdfauthor={Etsuo Kato}}
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcounter{result}
\newcommand{\result}[3]{%
  \par\Needspace{5\baselineskip}\medskip
  \refstepcounter{result}\label{res:#2}%
  \noindent\textbf{\color{ink}#1 \theresult\enspace\textperiodcentered\enspace #3}\par\nobreak\smallskip\noindent\ignorespaces}
\newcounter{auxlemma}
\renewcommand{\theauxlemma}{\Alph{auxlemma}}
\newcommand{\speciallemma}{%
  \par\Needspace{5\baselineskip}\medskip\refstepcounter{auxlemma}\label{res:A}%
  \noindent\textbf{\color{ink}Lemma \theauxlemma\enspace\textperiodcentered\enspace Automatic monotonicity on a tail}\par\nobreak\smallskip\noindent\ignorespaces}
\title{\color{ink}Two exponential maps determine\\the scale of Abel differences}
\author{Etsuo Kato}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
An Abel coordinate assigns one unit of height to each application of a map. For each of two distinct bases greater than \(e^{1/e}\), record which ordered pairs of points in \((1,\infty)\) have equal height differences. We prove that a nonconstant self-map carrying these relations into those of two target bases greater than \(e^{1/e}\) must be the identity and must preserve both base labels. The four coordinates may be chosen independently among strictly increasing Abel homeomorphisms. Uniform comparison of iterates and approximation by integer shifts force both height scales to equal one. A simultaneous semiconjugacy argument then identifies the bases. For all bases greater than one, a nonconstant map preserving the two relations on a common right ray also fixes the labels and agrees with the identity on a tail. No monotonicity of the map or lower bound on the target heights is assumed. For vertical translates of the exponential, the argument extends an earlier identification result for \(C^2\) coordinates to transition germs compared up to independent positive affine changes of the two height variables.

\end{abstract}

\section{The two observations}\label{sec:1}

Write \(E_b(x)=b^x\) for \(b>1\), \(I_*=(1,\infty)\) and \(\eta=e^{1/e}\). Superscripts on maps denote iteration, with negative indices denoting iterated inverses where defined. A tail is an interval of the form \((M,\infty)\). An identity of germs at infinity means equality on some tail.

A relative quantity with additive composition satisfies \[
r(x,y)+r(y,z)=r(x,z).
\] Fixing one point gives \(r(x,y)=A(x)-A(y)\) \cite{r1}. On a nondegenerate interval \(I\) let \(A\) be a strictly increasing homeomorphism onto an interval \(J\). Write \(\Delta_A(x,y)=A(x)-A(y)\). For example \(A(x)=\log x\) gives ratios after exponentiation, and \(A(x)=\log\log x\) on \((1,\infty)\) gives variable-base logarithms after exponentiation.

We consider two observations. A numerical table records \(\Delta_A\) itself. A second, weaker table records only the relation \[
\mathrm{Eq}_A(x,y,z,u)\iff\Delta_A(x,y)=\Delta_A(z,u).
\] Forward preservation requires each true instance to remain true after applying the same point map to all four entries. The two tables for different bases are tested separately. No equality across bases is observed.

For a strictly increasing map \(f:I\to I\), an Abel coordinate in this paper is such an \(A\) with \(A(f(x))=A(x)+1\). Where defined, the translations \[
F_s(x)=A^{-1}(A(x)+s)
\] preserve \(\Delta_A\). We compare several coordinates with a common transformation of their arguments. Simultaneous Abel equations also arise when several commuting maps are represented in one coordinate \cite{r2,r9}. Our pairs need not commute, and the two coordinates need not agree.

Iteration makes the height range unbounded above. On \(I_*\) an Abel coordinate for \(E_b\) exists exactly when \(b>\eta\). Indeed, \(\log x/x\) increases from zero to \(1/e\) and then decreases to zero, so bases \(1<b\le\eta\) have a fixed point in \(I_*\). For \(b>\eta\), let \(x_n=E_b^n(1)\) for \(n\ge0\). These points increase to infinity since \(E_b(x)>x\) and a finite limit would be fixed. Choose any strictly increasing homeomorphism \([1,b]\to[0,1]\) and extend it to \([x_n,x_{n+1}]\) by pulling back through \(E_b^n\) and adding \(n\). The endpoints agree. Restriction gives range \((0,\infty)\). Every such coordinate on \(I_*\) has a finite lower endpoint since \(A(x)=A(b^x)-1\to A(b)-1\) as \(x\downarrow1\). We may thus normalize each range to \((0,\infty)\) by a translation.

\noindent\textbf{Main result and context.} Theorem~\ref{res:11} shows that two equality relations determine the ordered bases and force every nonconstant preserving map to be the identity. The numerical case (Theorem~\ref{res:7}) follows directly from simultaneous semiconjugacy. In the shifted exponential setting, \cite[Theorem 7 and Corollary 9]{r6} gives explicit parameter recovery and identification of coordinate germs for \(C^2\) coordinates with positive derivatives. Corollary~\ref{res:8} below proves the identification statement for strictly increasing homeomorphisms. It gives no definable recovery formula. Theorem~\ref{res:11} further allows independent affine changes of the two heights. Its proof uses no periodic drift theorem or differentiability. For related questions about transitions and definability see \cite{r4,r5,r6,r7}.

Corollary~\ref{res:12} extends the conclusion to tails for all bases greater than one. Lemma~\ref{res:A} in Section~\ref{sec:6} establishes strict increase without assuming a lower bound on either target height. Corollary~\ref{res:13} identifies the parameters of a transition germ even after independent positive affine changes of its input and output. Proposition~\ref{res:14} classifies the nonconstant self-maps preserving two equality relations at a single base.

The elementary one-table facts in Propositions~\ref{res:1} and~\ref{res:9} are instances of uniqueness up to translation and positive affine transformation, respectively. For the measurement-theoretic setting see \cite[Chapter 4]{r8}. We give proofs for the precise one-way hypotheses used here.

\result{Proposition}{1}{One table}
Let \(A:I\to J\) and \(B:I'\to J'\) be strictly increasing homeomorphisms. For a nondegenerate subinterval \(V\subset I\) and any \(g:V\to I'\) the following are equivalent:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\Delta_B(g(x),g(y))=\Delta_A(x,y)\) for all \(x,y\in V\).
\item
  There is a constant \(s\) such that \(B(g(x))=A(x)+s\) on \(V\).
\end{enumerate}

The admissible constants are exactly those satisfying \(A(V)+s\subseteq J'\). If \(A,B\) are Abel coordinates for \(f,F\), respectively, then \(g(f(x))=F(g(x))\) whenever \(x,f(x)\in V\).

\begin{proof} Fix \(y\) in the first identity. The converse follows by subtraction. Both sides of the last assertion have \(B\)-coordinate \(A(x)+s+1\).
\end{proof}

In particular \(g\) is automatically continuous and strictly increasing. When \(J=(0,\infty)\) and \(V=I=I'\) with \(B=A\), all \(s\ge0\) are possible. A surjective self-map requires \(s=0\). Thus a meaningful question about the number of tables must specify whether proper embeddings are allowed.

\section{An affine rigidity lemma}\label{sec:2}

All tail identities below hold for every sufficiently large real argument, with thresholds allowed to depend on the maps. No estimate at infinity is assumed.

\result{Lemma}{2}{Translation and dilation}
Suppose \(d,D>0\), \(k,K>1\) and \(u,v\in\mathbb R\). Let \(g\) be a real-valued function on a right ray satisfying on a tail \[
g(x+d)=g(x)+D,\qquad
g(u+k(x-u))=v+K(g(x)-v). \tag{1}\label{eq:1}
\] If \(g\) is bounded on some closed interval of length \(d\) where the translation identity holds from its left endpoint onwards, then \(K=k\) and \[
g(x)=v+(D/d)(x-u)
\] on a tail. In particular strict monotonicity suffices.

\begin{proof} Put \(a=D/d\). The first identity makes \(g(x)-ax\) eventually periodic and bounded by translating the given interval forward. Thus \(g(x)=ax+O(1)\). Comparing coefficients of \(x\) in the second identity gives \(ak=Ka\). With \(K=k\) put \(\rho(x)=g(x)-v-a(x-u)\). Then \(\rho\) is bounded on a tail and \(\rho(u+k(x-u))=k\rho(x)\). For sufficiently large \(x>u\) all forward iterates remain there. Boundedness forces \(k^n\rho(x)\) to remain bounded, hence \(\rho(x)=0\).
\end{proof}

For later comparison with other families, suppose \(gf_i=F_i g\) eventually, \(g(x)\to\infty\), and each generator on either side restricts to a strictly increasing bijection from a tail onto a tail. Both the generators and their inverses tend to infinity. Substitution then gives \(g f_i^{-1}=F_i^{-1}g\) eventually, and induction works for each fixed finite word. The next proof obtains \eqref{eq:1} directly and needs no assumption on the limit of \(g\).

\section{One semiconjugacy theorem in two coordinates}\label{sec:3}

Let \(f_p(x)=e^x-p\).

\result{Theorem}{3}{Vertical change of origin}
Let \(p>q\) and \(P,Q\) be real. If \(g\) is strictly increasing on a right ray and intertwines \(f_p,f_q\) with \(f_P,f_Q\), respectively, on a tail, then \(P=p\), \(Q=q\) and \(g(x)=x\) eventually.

\begin{proof} Since \(f_q(x)>f_p(x)\), \(P>Q\). Set \(d=p-q\) and \(D=P-Q\). Subtracting the two equalities in the target and writing \(y=f_p(x)\) gives \(g(y+d)=g(y)+D\) throughout a right ray. Also \[
f_p(x+d)=-p+e^d(f_p(x)+p).
\] Applying \(g\) and using the translation identity in the argument gives \[
g(-p+e^d(y+p))=-P+e^D(g(y)+P).
\] Lemma~\ref{res:2} yields \(e^d=e^D\) and \(g(x)=x+p-P\) eventually. The first intertwining equality now says \(e^x-P=e^{x+p-P}-P\), forcing \(p=P\), whence \(q=Q\).
\end{proof}

\result{Proposition}{4}{A common conjugacy}
Set \(\theta(x)=\exp(\exp x)\) and \(p_b=-\log\log b\). The map \(b\mapsto p_b\) is a strictly decreasing bijection from \((1,\infty)\) onto \(\mathbb R\). The map \(\theta:\mathbb R\to I_*\) is a strictly increasing homeomorphism and \[
\theta f_{p_b}=E_b\theta\qquad(b>1).
\]

\begin{proof} Since \(\theta\) is the composition of two exponential maps, it is a strictly increasing homeomorphism onto \(I_*\). The identity follows from \(\exp(f_{p_b}(x))=(\log b)\theta(x)\). The inverse parameter map is \(p\mapsto\exp(\exp(-p))\), which is strictly decreasing.
\end{proof}

The parameter \(p_b\) agrees with the normalization in \cite[\S\,1.1]{r7}.

\result{Corollary}{5}{Two bases on a tail}
Let \(1<b<c\) and \(\beta,\gamma>1\). Suppose a strictly increasing real-valued map \(g\) on a right ray satisfies \[
g(b^x)=\beta^{g(x)},\qquad g(c^x)=\gamma^{g(x)} \tag{2}\label{eq:2}
\] on a tail. Then \(\beta=b\), \(\gamma=c\) and \(g(x)=x\) on a tail.

\begin{proof} Since \(b^x\) covers a tail, \eqref{eq:2} first gives eventual positivity of \(g\) and then \(g(b^x)>1\) eventually. Thus \(\theta^{-1}g\theta\) is defined on a tail. Apply Theorem~\ref{res:3} with \(p_b>p_c\) and target parameters \(p_\beta,p_\gamma\). Conversely, conjugating any map in Theorem~\ref{res:3} by \(\theta\) gives the hypotheses of this corollary.
\end{proof}

\result{Corollary}{6}{The full ray for every pair of bases}
For \(1<b<c\) and \(\beta,\gamma>1\), if \(g:I_*\to\mathbb R\) is strictly increasing and \eqref{eq:2} holds throughout \(I_*\), then \(\beta=b\), \(\gamma=c\) and \(g(x)=x\) throughout \(I_*\).

\begin{proof} Corollary~\ref{res:5} fixes the labels and a tail pointwise. Fixedness propagates forward along either map and backward whenever the preimage belongs to \(I_*\), since each iterate is injective on all of \(\mathbb R\). If \(c>\eta\), every forward \(E_c\)-orbit tends to infinity, which suffices.

For \(c\le\eta\) write \(l_a\le u_a\) for the two roots of \(a^x=x\), counted with multiplicity, for \(a=b,c\). The shape of \(\log x/x\) gives \[
1<l_b<l_c\le u_c<u_b.
\] Above \(u_c\), forward \(E_c\)-orbits increase to infinity. On \((l_b,u_b)\) the inverse \(\log_b\) maps the interval onto itself and exceeds the identity, so its iterates increase to \(u_b\) and eventually exceed \(u_c\). All points of this interval are therefore fixed by \(g\). Finally, for \(1<x\le l_b\) the forward \(E_c\)-orbit increases to \(l_c\) and enters \((l_b,u_b)\). Each finite limit asserted here follows by continuity and the absence of an intervening fixed point. This also treats \(l_c=u_c\).
\end{proof}

\section{Numerical observations and transition germs}\label{sec:4}

\result{Theorem}{7}{Two Abel difference tables}
Let \(b,c,\beta,\gamma>\eta\) with \(b<c\). Choose independently any strictly increasing Abel coordinates \(A_b,A_c\) for \(E_b,E_c\) and \(B_\beta,B_\gamma\) for \(E_\beta,E_\gamma\) on \(I_*\). If the target labels coincide, the two target coordinates may still be chosen independently, with subscripts interpreted by position. Suppose a map \(g:I_*\to I_*\) satisfies for every \(x,y\in I_*\) \[
\begin{aligned}
\Delta_{B_\beta}(g(x),g(y))&=\Delta_{A_b}(x,y),\\
\Delta_{B_\gamma}(g(x),g(y))&=\Delta_{A_c}(x,y).
\end{aligned} \tag{3}\label{eq:3}
\] Then \(g\) is the identity, the two base labels agree in their respective positions, and the corresponding coordinates differ only by additive constants. These conditions also suffice.

\begin{proof} Proposition~\ref{res:1} gives strict increase and \eqref{eq:2}. Apply Corollary~\ref{res:6} and then Proposition~\ref{res:1}. The converse follows by subtraction.
\end{proof}

For \(p>q\), consider \(f_p,f_q\) and \(f_P,f_Q\). Take coordinates on invariant right rays, a common source tail \(V\), and a map from \(V\) into the intersection of the target domains. Preservation of both numerical tables on \(V\) gives the two intertwining identities eventually by Proposition~\ref{res:1}. Theorem~\ref{res:3} fixes the labels and the map on a tail.

\result{Corollary}{8}{Identification from a transition germ}
Let \(p>q\) and let \(A_p,A_q,B_P,B_Q\) be as in the preceding paragraph. If \[
A_p\circ A_q^{-1}=B_P\circ B_Q^{-1}
\] as germs, then \(p=P\), \(q=Q\), \(A_p=B_P\) and \(A_q=B_Q\) with coordinate equalities understood as germs.

\begin{proof} On a common tail \(g=B_Q^{-1}A_q=B_P^{-1}A_p\) is well defined since all height ranges contain tails. The preceding result gives \(g(x)=x\) eventually and identifies the labels. Substitution gives both coordinate identities.
\end{proof}

Conversely, numerical preservation gives \(B_P g=A_p+s\) and \(B_Q g=A_q+S\). Replacing the target coordinates by \(B_P-s,B_Q-S\) yields equality of transition germs. In the smooth setting the two target parameters are distinct by strict increase and the intertwining identities, so \cite[Corollary 9]{r6} also gives this numerical conclusion on a tail. The proof here avoids that smoothness assumption.

\section{Equality alone}\label{sec:5}

\result{Proposition}{9}{The remaining scale}
For strictly increasing coordinates \(A,B\) and a strictly increasing map \(g\) between the underlying intervals, forward preservation of \(\mathrm{Eq}_A\) into \(\mathrm{Eq}_B\) is equivalent to \[
B(g(x))=r A(x)+s,\qquad r>0.
\]

\begin{proof} Put \(L=B\circ g\circ A^{-1}\). Equal differences on the two sides of any midpoint imply that \(L\) preserves that midpoint. Repeated bisection gives linear interpolation at dyadic fractions. Monotonicity squeezes every intermediate value between dyadic values. Affine formulas on overlapping subintervals agree, so one formula holds throughout the interval. The converse is immediate.
\end{proof}

Under these hypotheses one preserved nonzero numerical difference forces \(r=1\). We now remove the need to calibrate either table.

For \(a,d>\eta\), a stronger estimate appears in \cite[Proposition 3.1]{r4} (see also the references there). With \(h=\log d/\log a\), it gives \[
 E_a^{-n}(E_d^n(x))=hx+\log_a h+O(d^{-x})
\] uniformly for \(n\ge2\) on a tail. At \(n=1\) the left side is \(hx\). Applying \(E_a^n\) to the resulting constant bounds about \(hx\) gives \eqref{eq:4} below in that range of bases. We give a direct proof of the weaker bound for all \(a,d>1\) and derive the height comparison without any smoothness assumption.

\result{Lemma}{10}{Uniform comparison of iterates and heights}
Let \(a,d>1\) and \(h=\log d/\log a\). There exist \(C>0\) and \(X>1\), independent of \(n\), such that for every \(x\ge X\) and integer \(n\ge1\), \[
 E_a^n(hx-C)\le E_d^n(x)\le E_a^n(hx+C). \tag{4}\label{eq:4}
\] If \(A_a,B_d\) are strictly increasing Abel coordinates for \(E_a,E_d\) on invariant right rays, then \(A_a(x)-B_d(x)=O(1)\) as \(x\to\infty\).

\begin{proof} Choose \(C\) so that \(a^{-C}<\min(1,h)\) and \(a^C>\max(1,h)\). Write \(\ell_\pm(x)=hx\pm C\). For sufficiently large \(x\), \[
 E_a(\ell_-(x))=a^{-C}d^x\le \ell_-(E_d(x)),\qquad
 E_a(\ell_+(x))=a^C d^x\ge \ell_+(E_d(x)).
\] Choose \(X\) so these hold on \([X,\infty)\) and \(E_d(x)>x\) there. Induction gives \(E_a^j(\ell_-(x))\le \ell_-(E_d^j(x))\) and \(E_a^j(\ell_+(x))\ge \ell_+(E_d^j(x))\) for all \(j\ge0\). At the last step use \[
 E_a^n(\ell_-(x))\le a^{-C} E_d^n(x),\qquad
 E_a^n(\ell_+(x))\ge a^C E_d^n(x),
\] by applying \(E_a\) to the bounds at depth \(n-1\), including depth zero. This proves \eqref{eq:4}.

Fix \(x_0\ge X\) sufficiently large for all three initial points to lie in the respective domains. At \(z_n=E_d^n(x_0)\), \eqref{eq:4} brackets \(A_a(z_n)-n\) between \(A_a(\ell_-(x_0))\) and \(A_a(\ell_+(x_0))\), while \(B_d(z_n)-n=B_d(x_0)\). Since \(z_n\to\infty\), monotonicity between consecutive \(z_n\) gives the bounded difference everywhere on a tail.
\end{proof}

\result{Theorem}{11}{Two equality relations determine both scales and labels}
Take the bases and independent coordinates of Theorem~\ref{res:7}, with \(b<c\). Suppose \(g:I_*\to I_*\) is nonconstant and preserves \[
 \mathrm{Eq}_{A_b}\ \Longrightarrow\ \mathrm{Eq}_{B_\beta},
 \qquad
 \mathrm{Eq}_{A_c}\ \Longrightarrow\ \mathrm{Eq}_{B_\gamma}
\] in the forward direction on every quadruple. Then \(\beta=b\), \(\gamma=c\), \(g(x)=x\) everywhere, and corresponding coordinates differ only by constants. Conversely these conclusions suffice. Constant maps always preserve both relations.

\begin{proof} Normalize the four height ranges to \((0,\infty)\) as in Section~\ref{sec:1}. We first obtain a common scale. We then compare long iterates whose rescaled depths approach integers. This gives power bounds for \(g\), which force the scale to be one.

\noindent\textbf{Step 1. Affine heights.} Put \(T_b=A_b^{-1}\) and \(L=B_\beta\circ g\circ T_b\). For \(d>0\) the increment \(L(t+d)-L(t)\) is independent of \(t>0\). It cannot be negative, since repetition would contradict positivity of \(L\). Thus \(L\) is nondecreasing. If an increment vanished, \(L\) would be constant on every \([t,t+d]\), hence constant everywhere. This contradicts the hypothesis. Thus \(g\) is strictly increasing. Proposition~\ref{res:9} gives \[
 B_\beta(g(x))=rA_b(x)+s,\qquad
 B_\gamma(g(x))=R A_c(x)+S, \tag{5}\label{eq:5}
\] where \(r,R>0\) and \(s,S\ge0\). In particular \(g\) is continuous and tends to infinity. Lemma~\ref{res:10} gives \(A_c(x)=A_b(x)+O(1)\) and \(B_\gamma(g(x))=B_\beta(g(x))+O(1)\), even if the target bases coincide. Subtraction gives \(r=R\).

\noindent\textbf{Step 2. Approximate integer shifts.} Choose positive integers \(n_j,m_j\to\infty\) such that \(\epsilon_j=rn_j-m_j\to0\). For rational \(r\) take exact multiples. For irrational \(r\), two of the \(N+1\) fractional parts of \(0,r,\ldots,Nr\) lie in one of \(N\) equal subintervals of \([0,1)\). Their index difference gives an error at most \(1/N\), and no bounded set of positive differences can achieve arbitrarily small errors.

For each target coordinate \(B_i\), \(i=\beta,\gamma\) by position, put \[
 W_{i,j}(z)=B_i^{-1}(B_i(z)+\epsilon_j).
\] At every fixed \(z>1\) this is defined for large \(j\) and tends to \(z\). By \eqref{eq:5} and the Abel equations, \[
 g(E_b^{n_j}(x))=E_\beta^{m_j}(W_{\beta,j}(g(x))),\qquad
 g(E_c^{n_j}(x))=E_\gamma^{m_j}(W_{\gamma,j}(g(x))). \tag{6}\label{eq:6}
\] Indeed both sides of the first identity have \(B_\beta\)-height \(B_\beta(g(x))+rn_j\), and the second identity follows in the other coordinate.

\noindent\textbf{Step 3. Comparing the two bases.} Set \(k=\log c/\log b>1\), \(K=\log\gamma/\log\beta>0\). Use \eqref{eq:4} for \((b,c)\) with constant \(C\) and for \((\beta,\gamma)\) with constant \(C'\). We claim that for all sufficiently large \(x\), \[
 g(kx-C)\le K g(x)+C',\qquad
 g(kx+C)\ge K g(x)-C'. \tag{7}\label{eq:7}
\] Choose a threshold for \(x\) large enough that \eqref{eq:4} holds on the source side at every depth, \(kx-C>1\), and \(g(x)\) is strictly above the target threshold. Fix any \(x\) beyond it. The index from which the following comparisons hold may depend on this \(x\). Write \(v_j=W_{\gamma,j}(g(x))\) and \(u_j^\pm=W_{\beta,j}(g(kx\pm C))\). Applying \(g\) to \eqref{eq:4} at depth \(n_j\) and using \eqref{eq:6} gives \[
 E_\beta^{m_j}(u_j^-)\le E_\gamma^{m_j}(v_j)\le E_\beta^{m_j}(u_j^+).
\] The middle term also lies between \(E_\beta^{m_j}(Kv_j-C')\) and \(E_\beta^{m_j}(Kv_j+C')\) since \(v_j\to g(x)\). By strict increase, \(u_j^-\le Kv_j+C'\) and \(u_j^+\ge Kv_j-C'\). Letting \(j\to\infty\) proves \eqref{eq:7}. The perturbations are removed only after canceling the large iterates. No estimate of their amplification is needed.

\noindent\textbf{Step 4. Growth and calibration.} If \(K<1\), the first inequality of \eqref{eq:7} contradicts \(kx-C>x\) and \(g(x)\to\infty\). If \(K=1\), the target maps coincide. In the preceding display this gives \(u_j^-\le v_j\), hence \(g(kx-C)\le g(x)\), again impossible. Thus \(K>1\).

Choose \(1<k_-<k<k_+\) and \(1<K_-<K<K_+\). By \eqref{eq:7} and monotonicity, eventually \[
 g(k_-x)\le K_+ g(x),\qquad g(k_+x)\ge K_-g(x).
\] Starting at a fixed large \(x_0\), iterate the first inequality up to \(\lceil\log_{k_-}(x/x_0)\rceil\) and the second up to \(\lfloor\log_{k_+}(x/x_0)\rfloor\). Monotonicity gives \[
 c_1 x^{\log K_-/\log k_+}\le g(x)\le c_2 x^{\log K_+/\log k_-}
\] for some \(c_1,c_2>0\). Both exponents are positive. Consequently \(\log_b x<g(x)<b^x\) eventually, so \(|A_b(g(x))-A_b(x)|\le1\). Lemma~\ref{res:10} gives \(B_\beta(g(x))=A_b(g(x))+O(1)\). The first equation of \eqref{eq:5} now yields \((r-1)A_b(x)=O(1)\). Since \(A_b\) is unbounded, \(r=R=1\). Subtraction in \eqref{eq:5} gives \eqref{eq:3}, so Theorem~\ref{res:7} finishes the proof. The converse and the assertion about constants follow directly from the definitions.
\end{proof}

\section{From rays to transition germs}\label{sec:6}

\speciallemma
Let \(1<b<c\) and \(\beta,\gamma>1\). Choose strictly increasing Abel coordinates \(A_b,A_c,B_\beta,B_\gamma\) as indexed in Theorem~\ref{res:11} on possibly different invariant open right rays for their respective maps. Suppose a nonconstant map \(g\) sends a common source tail \(V\) into the intersection of the target domains and preserves both equality relations on \(V\). Then \(g\) is strictly increasing on all of \(V\).

\begin{proof} We first show that a lower bound on either observed target height suffices. We then rule out the case in which both are unbounded below by comparing a periodic function along an arithmetic progression with a strictly monotone sequence.

\noindent\textbf{Increments.} Write \[
 U_1=B_\beta\circ g,\qquad U_2=B_\gamma\circ g.
\] If either function is bounded below, write \(L\) for that function expressed in its source height, namely \(U_1\circ A_b^{-1}\) on \(A_b(V)\) or \(U_2\circ A_c^{-1}\) on \(A_c(V)\). For \(d>0\) the increment \(L(t+d)-L(t)\) is independent of \(t\) by equality preservation. It cannot be negative since the height interval is unbounded above and \(L\) is bounded below. Thus \(L\) is nondecreasing. A zero increment would make \(L\) constant on every \([t,t+d]\), contradicting nonconstancy. Hence \(g\) is strictly increasing on \(V\).

\noindent\textbf{A common target map.} Suppose instead that both \(U_1\) and \(U_2\) are unbounded below. For either target coordinate \(B\) with base \(a\), let \((M,\infty)\) be its domain. If the domain is the whole line, then \(B(y)=B(a^y)-1\to B(0)-1\) as \(y\to-\infty\), a contradiction. For finite \(M\), invariance gives \(a^M\ge M\). Strict inequality would give \(B(y)\to B(a^M)-1\) as \(y\downarrow M\), also impossible. Thus \(M=a^M>0\), which in turn gives \(M=a^M>1\). Since \(B\) is increasing and unbounded below on \(g(V)\), we must have \(\inf g(V)=M\). Both endpoints therefore equal the same number \(u\), and \(\beta=\gamma=u^{1/u}\).

Both target coordinates now have domain \((u,\infty)\) and range \(\mathbb R\), since they are unbounded in both directions. The function \[
 \psi(t)=B_\gamma(B_\beta^{-1}(t))-t
\] is continuous and one-periodic by the two Abel equations for the same map. In particular \[
 U_2(x)-U_1(x)=\psi(U_1(x)) \qquad(x\in V). \tag{8}\label{eq:8}
\]

\noindent\textbf{Regularity of one height.} Equality preservation for \(A_b\) gives a fixed increment \(a_0=U_1(E_b(x))-U_1(x)\) for all sufficiently large \(x\). For \(A_c\) it gives a function \(\lambda:\mathbb R\to\mathbb R\) such that \[
 U_2(y)-U_2(x)=\lambda(A_c(y)-A_c(x))\qquad(x,y\in V).
\] Indeed every real difference occurs in the interval \(A_c(V)\), and equal differences have equal images. Taking three heights \(t,t+d,t+d+e\) with \(t\) sufficiently large proves additivity for arbitrary real \(d,e\).

Set \(\delta(x)=A_c(E_b(x))-A_c(x)\) on a tail. By \eqref{eq:8}, \[
 \lambda(\delta(x))=a_0+\psi(U_1(x)+a_0)-\psi(U_1(x)).
\] The right side is bounded. The continuous function \(\delta\) is nonconstant on every tail. Otherwise \(E_b\) and \(E_c\) would act as translations in the same coordinate \(A_c\) and commute for large \(x\), whereas \[
 \frac{\log(E_b(E_c(x)))}{\log(E_c(E_b(x)))}
 =\frac{\log b}{\log c}\left(\frac cb\right)^x\longrightarrow\infty .
\] The image of \(\delta\) therefore contains a nondegenerate interval on which \(\lambda\) is bounded. We use the classical boundedness criterion for additive functions. Taking differences bounds \(\lambda\) on a neighborhood of zero. If \(|\lambda(t)|\le C_0\) for \(|t|<\varepsilon_0\), then \(|\lambda(t)|\le C_0/n\) for \(|t|<\varepsilon_0/n\) by additivity. Hence \(\lambda\) is continuous at zero and therefore everywhere. Since \(\lambda(q)=q\lambda(1)\) for rational \(q\), density gives \(\lambda(t)=\rho t\) for all real \(t\), with \(\rho=\lambda(1)\). We obtain \(U_2(x)=\rho A_c(x)+S\) throughout \(V\), with \(\rho\ne0\) by nonconstancy.

\noindent\textbf{A strictly monotone sequence cannot return to its initial value.} Fix \(x_0\) so large that \(x_n=E_b^n(x_0)\) stays in the preceding tail and increases to infinity. Then \(U_1(x_n)=U_1(x_0)+na_0\). Lemma~\ref{res:10} gives \(A_c(x_n)=A_b(x_0)+n+O(1)\). Since \(U_2-U_1\) is bounded, comparing the coefficients of \(n\) gives \(a_0=\rho\). Consequently \[
 \psi(U_1(x_0)+n\rho)=\rho\bigl(A_c(x_n)-n\bigr)+S-U_1(x_0). \tag{9}\label{eq:9}
\] The sequence \(A_c(x_n)-n\) is strictly decreasing because \[
 A_c(x_{n+1})=A_c(E_b(x_n))<A_c(E_c(x_n))=A_c(x_n)+1.
\] Thus the right side of \eqref{eq:9} is strictly monotone for either sign of \(\rho\). Yet the left side has a subsequence returning to its initial value in the limit. Apply the integer approximation in Step 2 of Theorem~\ref{res:11} to \(|\rho|\) to get \(n_j\to\infty\) with \(n_j\rho\) approaching integers. Periodicity and continuity give \(\psi(U_1(x_0)+n_j\rho)\to \psi(U_1(x_0))\). This is impossible since every term after the first is separated from the initial value by at least the first nonzero step. At least one of \(U_1,U_2\) is therefore bounded below on \(V\), so the increment argument proves strict increase on \(V\).
\end{proof}

\result{Corollary}{12}{Equality on a tail}
\textbf{(i) Exponential bases.} Let \(1<b<c\) and \(\beta,\gamma>1\). Choose strictly increasing Abel coordinates \(A_b,A_c,B_\beta,B_\gamma\) as indexed in Theorem~\ref{res:11} on possibly different invariant open right rays for their respective maps. Suppose a nonconstant map \(g\) sends a common source tail \(V\) into the intersection of the target domains and preserves both equality relations on \(V\). Then \(g\) is strictly increasing on \(V\), \(\beta=b\), \(\gamma=c\), and \(g(x)=x\) on a tail. Corresponding coordinate germs differ by additive constants.

\noindent\textbf{(ii) Vertical translates.} The same conclusion holds under the corresponding assumptions for \(f_p,f_q\) with \(p>q\) and targets \(f_P,f_Q\) with arbitrary real \(P,Q\). In this case \(P=p\) and \(Q=q\).

\begin{proof}[Proof of (i)] Lemma~\ref{res:A} gives strict increase on \(V\). Proposition~\ref{res:9} gives \eqref{eq:5} there with arbitrary real offsets. As \(A_b(x)\to\infty\) and \(r>0\), the first equation forces \(g(x)\to\infty\) and makes \(g\) continuous. Lemma~\ref{res:10} again gives \(r=R\).

We now apply Steps 2--4 of Theorem~\ref{res:11}. Shrink the source tail so both source maps exceed the identity there and their forward iterates stay there. Each target height interval contains a tail. For fixed, sufficiently large input points the height perturbations in Step 2 of Theorem~\ref{res:11} remain inside these intervals for all large \(j\), since the heights are interior points. In Step 3 of Theorem~\ref{res:11}, increase the threshold so that \(x\) and \(kx\pm C\) all lie in the source tail. The target threshold is reached because \(g(x)\to\infty\). Thus \eqref{eq:6} and \eqref{eq:7} hold with the same order of quantifiers as before. In Step 4 of Theorem~\ref{res:11}, the three arguments \(\log_b x,g(x),b^x\) eventually belong to the domain of \(A_b\). The power bounds and height comparison therefore give \(r=R=1\). Proposition~\ref{res:1} now yields \eqref{eq:2} on a tail, and Corollary~\ref{res:5} gives the conclusion.
\end{proof}

\begin{proof}[Proof of (ii)] Send each coordinate \(A\) to \(A\circ\theta^{-1}\) and the point map to \(\theta g\theta^{-1}\). Proposition~\ref{res:4} carries invariant right rays to invariant right rays and preserves both relations under this change of variables. Part (i) fixes both base labels, hence \(P=p\), \(Q=q\), and fixes the point map on a tail.
\end{proof}

\result{Corollary}{13}{Independent affine changes of height}
With the vertical maps and coordinates of Corollary~\ref{res:8} put \[
 H=A_p\circ A_q^{-1},\qquad G=B_P\circ B_Q^{-1}.
\] Let \(r,R>0\) and \(s,S\in\mathbb R\). Then \[
 G(rt+s)=R H(t)+S
\] as germs at infinity if and only if \[
 P=p,\quad Q=q,\quad r=R=1,\qquad
 B_Q=A_q+s,\quad B_P=A_p+S
\] with both coordinate equalities interpreted as germs.

\begin{proof} On a sufficiently late source tail define \(g(x)=B_Q^{-1}(rA_q(x)+s)\). It is strictly increasing and tends to infinity, so both target coordinates are defined at \(g(x)\) eventually. Substituting \(t=A_q(x)\) gives \(B_P(g(x))=R A_p(x)+S\). Both positive affine formulas preserve equality of differences. Corollary~\ref{res:12}(ii) gives \(P=p\), \(Q=q\) and \(g(x)=x\) eventually. Taking increments along \(f_q\) in \(B_Q=rA_q+s\) and along \(f_p\) in \(B_P=RA_p+S\) gives \(1=r\) and \(1=R\). Conversely, substituting the coordinate equalities in \(G(t+s)\) gives \(H(t)+S\).
\end{proof}

Corollary~\ref{res:8} is the special case \(r=R=1\) and \(s=S=0\). Its direct proof uses only numerical preservation.

\section{How many tables are needed?}\label{sec:7}

Normalize every height range on \(I_*\) to \((0,\infty)\) by translation, which leaves both kinds of tables unchanged. Here each table is fixed individually, using the same coordinate on the source and target sides. Rigidity means that only the identity preserves all the specified tables within the class of maps under consideration.

\noindent\textbf{Nonconstant self-maps.} For one base \(b>\eta\), the nonidentity map \(E_b\) preserves every numerical difference table for that base, hence every equality relation, however many coordinates are used. Two distinct bases are therefore necessary and, by Theorems~\ref{res:7} and~\ref{res:11}, sufficient for either kind of rigidity. For numerical tables preservation itself excludes constant maps.

\noindent\textbf{Bijections.} One numerical table suffices by Proposition~\ref{res:1}, since the only translation onto the same positive height ray is the identity. One equality relation never suffices. For a normalized coordinate \(A\), every \(x\mapsto A^{-1}(rA(x))\) with \(r>0\) is a preserving bijection. Two distinct bases suffice by Theorem~\ref{res:11}. For a family with one chosen coordinate per base, such as the normalized Kneser coordinates \cite{r3}, two distinct bases are thus necessary as well.

\result{Proposition}{14}{Two coordinates at one base}
Let \(A,B\) be normalized Abel coordinates for the same \(E_b\) on \(I_*\). Put \(\varphi=B\circ A^{-1}\) and \(w(t)=\varphi(t)-t\). The nonconstant self-maps preserving both \(\mathrm{Eq}_A\) and \(\mathrm{Eq}_B\) are exactly the following.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(A=B\), they are \(x\mapsto A^{-1}(rA(x)+s)\) for \(r>0\) and \(s\ge0\).
\item
  If \(A\ne B\), the function \(w\) has least positive period \(1/m\) for a positive integer \(m\), and the maps are \[
  g_j(x)=A^{-1}\bigl(A(x)+j/m\bigr),\qquad j=0,1,2,\ldots .
  \]
\end{enumerate}

In case 2, \(g_0\) is the identity and every \(g_j\) with \(j>0\) omits the points of \(A\)-height at most \(j/m\). In particular, the two relations are rigid among bijections if and only if \(A\ne B\).

\begin{proof} By the increment argument in Step 1 of Theorem~\ref{res:11}, every such map \(g\) is strictly increasing. Proposition~\ref{res:9} gives \[
 A\circ g=rA+s,\qquad B\circ g=RB+S,
\] where \(r,R>0\) and \(s,S\ge0\). This proves the first case, including the converse by substitution.

Suppose \(A\ne B\). The common Abel equation gives \(\varphi(t+1)=\varphi(t)+1\), so \(w\) is continuous and one-periodic. Extend it to \(\mathbb R\) by periodicity. Since \(\varphi\) maps the positive ray increasingly onto itself, \(w(0+)=0\). Thus \(w\) is nonconstant, as a constant would give \(\varphi(t)=t\).

\noindent\textbf{Determining the scale.} The formulas for \(g\) imply \(\varphi(rt+s)=R\varphi(t)+S\). Since \(w\) is bounded, division by \(t\) and passage to infinity give \(r=R\). Consequently \[
 w(rt+s)=r w(t)+S-s.
\] On every right ray the difference between the maximum and minimum of \(w\) has the same positive value \(\omega\), by periodicity. As \(t\) ranges over \((0,\infty)\), the argument \(rt+s\) covers \((s,\infty)\). Comparing the two oscillations gives \(\omega=r\omega\), hence \(r=1\). Iteration now gives \(w(t+ns)-w(t)=n(S-s)\) for every positive integer \(n\). Boundedness forces \(S=s\).

\noindent\textbf{Determining the shifts.} We have \(w(t+s)=w(t)\) for \(t>0\), hence for all real \(t\) by one-periodicity. The periods form a closed additive subgroup of \(\mathbb R\) containing \(1\). If arbitrarily small positive periods existed, their integer multiples would approximate every real number, making every real number a period by continuity. This would contradict nonconstancy. The infimum of the positive periods is therefore positive and is attained by closedness. Division with remainder shows that every period is an integer multiple of this minimum. Since \(1\) is a period, the minimum is \(1/m\) for some positive integer \(m\).

Thus \(s=j/m\) with \(j\ge0\) integral. Conversely, for every such \(s\), \(\varphi(t+s)=\varphi(t)+s\), so the displayed map translates both coordinates by \(s\) and even preserves both numerical tables. Only \(s=0\) gives a surjection. In the first case, all \(r>0\) with \(s=0\) give bijections.
\end{proof}

\noindent\textbf{Examples.} Every positive integer \(m\) occurs. Set \[
 \varphi(t)=t+\frac{1}{10m}\sin(2\pi m t),\qquad B=\varphi\circ A.
\] Here \(\varphi(0)=0\), \(\varphi'(t)\ge1-\pi/5>0\) and \(\varphi(t+1)=\varphi(t)+1\). The sine term has least positive period \(1/m\). For \(m=1\) the preserving maps are exactly the nonnegative iterates of \(E_b\). In general \(g_1^m=E_b\).

\noindent\textbf{Rigidity criterion.} A nonempty family of equality relations is rigid among bijections exactly when it contains two distinct normalized coordinates. It is rigid among nonconstant self-maps exactly when it contains two distinct bases. Indeed a coordinate determines its base through \(E_b(x)=A^{-1}(A(x)+1)\). Thus Theorem~\ref{res:11} and Proposition~\ref{res:14} cover every pair of distinct coordinates, and the one-table and one-base examples above give necessity in the respective classes. Before normalization, distinct normalized coordinates correspond to pairs for which \(B-A\) is nonconstant.

\section{Remarks}\label{sec:8}

\noindent\textbf{Families with unknown labels.} For a family of at least two distinct bases greater than \(\eta\), assign each base an arbitrary target base greater than \(\eta\). If one nonconstant point map preserves each corresponding equality relation, apply Theorem~\ref{res:11} to every pair in increasing source order. The assignment fixes every base and the map fixes every point. For numerical differences or individual heights, nonconstancy follows automatically.

\noindent\textbf{Definability.} An automorphism of a numerical graph may also act on height entries. Even triviality of an automorphism group of a particular structure does not by itself imply parameter-free definability. No definition of arithmetic from two named graphs follows here.

\noindent\textbf{Question.} Which other pairs of strictly increasing maps admit fixed words in the maps and their inverses that become a translation and a dilation after one common coordinate change? Proposition~\ref{res:4} shows why the two exponential descriptions in this paper constitute a single example.

\clearpage
\pdfbookmark[1]{References}{references}

\pdfbookmark[1]{AI assistance}{assistance}
\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) developed the mathematical arguments, checked proofs, searched the literature, and drafted, revised and typeset the manuscript. Anthropic Claude Opus 5.6 reviewed seven successive drafts. Its contributions included the common conjugacy, the extension to the full ray, the comparison of iterates for unequal base labels, and proposals for the results on tails, affine changes of height and the classification at one base. It also identified the need to distinguish bijections from general self-maps and suggested the automatic monotonicity argument. ChatGPT developed the proof using uniform comparison and integer approximation in Theorem~\ref{res:11} and the recurrence argument in Lemma~\ref{res:A}. Google Gemini 3.1 Pro reviewed the first three drafts, checked proofs and suggested clarifications of notation, domains and references.
\end{document}